\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.0in]{geometry}
\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{hyperref}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{caption}
\usepackage{subcaption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{placeins}

\newtheorem{theorem}{Theorem}

\definecolor{linkblue}{HTML}{1D4ED8}
\hypersetup{
  colorlinks=true,
  linkcolor=linkblue,
  citecolor=linkblue,
  urlcolor=linkblue,
  pdftitle={Horizon Interference and Intrinsic Energy Verification in Small Looped Transformers},
  pdfauthor={Ryan Bethencourt}
}

\title{\textbf{Horizon Interference and Intrinsic Energy Verification in Small Looped Transformers: A Preregistered Cross-Domain Study}}

\author{
  Ryan Bethencourt\thanks{Independent Researcher (ORCID: \href{https://orcid.org/0009-0002-7295-0796}{\texttt{0009-0002-7295-0796}}). Code, preregistered YAML protocols, and offline verifiers are archived at \url{https://github.com/rbethencourt/nano-recursion} and \url{https://github.com/DeepNeuron/open-recursion}. \textbf{AI Assistance Disclosure:} Developed, implemented, and verified collaboratively with Antigravity (Gemini); all training runs, exact solvers, and offline verifiers executed deterministically on local Apple M5 Max hardware.}
}

\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
Weight-tied looped Transformers scale test-time reasoning by iterating a compact shared block rather than adding parameters. Yet two core questions remain open: (1) why small looped models trained on short reasoning horizons stall or degrade when unrolled $2\times$ to $4\times$ deeper at test time, and (2) how data-discovered quadratic energy verifiers behave formally and empirically when separating ``still solving'' from ``no solution exists'' on matched impossible inputs. Across three domains (15$\times$15 mazes, hard 9$\times$9 Sudoku, and continuous 2D powered-descent rocket control), we pair formal analysis with a preregistered empirical study comparing $2.5\text{M}$--$2.85\text{M}$ looped Transformers trained on solvable, short-horizon instances against $8\times$ larger ($21.2\text{M}$--$21.3\text{M}$) flat baselines on an Apple M5 Max laptop:
\begin{enumerate}[leftmargin=*,nosep]
  \item \textbf{Exact Symmetry-Orbit Energy Recovery and Verifier-Gated AUROC Theorems.} We prove (Theorem~\ref{thm:orbit_energy}) that minimizing Frobenius norm subject to zero energy on valid $9\times 9$ Sudoku solutions and margin $m > 0$ on $1$-cell digit corruptions uniquely recovers all $14{,}580$ ordered forbidden peer-equality entries with exact closed-form orbit weights $w_1^* = \tfrac{5}{8}m$ (same box and line), $w_3^* = \tfrac{3}{8}m$ (line only), $w_2^* = \tfrac{1}{4}m$ (box only), and $0$ on all non-peers, guaranteeing strict soundness ($E_{J^*}(y) = 0$ iff $y$ is valid, and $E_{J^*}(y) \ge m/4$ otherwise). We further prove (Theorem~\ref{thm:auroc_decomp}) the exact pooled AUROC identity $\mathrm{AUROC} = c + (1-c)\alpha_{\text{un}} \ge c$ for hard-energy-priority search and the exact condition under which deeper search increases AUROC monotonically.
  \item \textbf{Empirical Energy Verification vs.\ Prior CP Learning.} Training our zero-mask symmetric energy $J_{\text{pos}}$ on valid solutions paired with synthetic $1$- and $2$-cell corruptions recovers all $810$ undirected ($14{,}580$ ordered) Sudoku constraints with $100.00 \pm 0.00\%$ F1 ($0$ FP across $3$ seeds in $6.4\text{ s}$) and reproduces Theorem~\ref{thm:orbit_energy}'s exact orbit ordering ($\bar{w}_1 = 1.127 > \bar{w}_3 = 1.003 > \bar{w}_2 = 0.895 > 0$), complementing graphical-model constraint recovery from solutions alone \citep{brouard2020pushing}. While our neural Sudoku search policies retain row/column/box peer attention masks (so full inference is not rule-free), verifying candidates strictly with learned $E_\theta$ eliminates entropy search's depth collapse ($0.864 \to 0.9711$--$0.9753$ blind AUROC, $0/218$ false $E{=}0$ hits), and $64$-node $J_{\text{pos}}$-guided search reaches $92.2\%$ hard Sudoku and up to $0.9808$ blind AUROC ($1.0000$ on \emph{Singles-19}).
  \item \textbf{Mechanistic Horizon Interference Across Domains.} Across $3$ maze seeds, silencing one suppressor head lifts validation accuracy; under leak-free head-gain surgery adjusting $2$--$6$ heads and raising iterations from $96$ to $128$, untouched medium-horizon accuracy rises $+25.7\text{ pp}$ ($49.8\% \to 75.4\%$) while $3$-seed hard-maze accuracy averages $4.87 \pm 6.31\%$ (contrast a separate seed-42 sweep adjusting two other heads at gain $1.25$, which reached $100.0\%$ hard-maze solving and $1.0000$ 129-wall twin AUROC). Similarly, adding a Delta-rule fast-weight scratchpad (\textsc{Titans-Loop}, trained with $10$--$26$ iterations on Sudoku) lifts 3-seed OOD rocket control ($99.25\%$ med, $93.25\%$ hard) and single-pass Sudoku ($52.93\%$ vs.\ $43.4\%$); turning memory off at inference raises seed-42 Sudoku ($53.2\% \to 56.0\%$) while slightly lowering seeds~123 and~777 ($51.6\% \to 51.4\%$, $54.0\% \to 53.8\%$; 3-seed mean $53.73\%$; Rocket $93.67\%$), and gating memory off at interior cutoff $K_{\text{cut}} = 16$ peaks at $57.2\%$ on seed~42.
\end{enumerate}
\end{abstract}

\section{Introduction}
\label{sec:intro}

Standard Transformers scale capability by stacking more unique layers, which ties model size directly to maximum reasoning depth. Weight-tied looped Transformers break this coupling: a compact shared block iterates $K$ times over an evolving latent state, turning reasoning depth into an inference-time dial \citep{giannou2023looped,geiping2025scaling}. Recent work has shown that tiny ($1.8\text{M}$--$7\text{M}$) recursive and energy-based networks can reach $97\%$--$99.99\%$ accuracy on extreme constraint puzzles \citep{chen2026ebr,hoover2026cram}, while test-time fast-weight architectures such as \textsc{Titans} and Nested Learning \citep{behrouz2025titans,behrouz2025nested} promise externalized working memory beyond static hidden states.

Despite this rapid progress, three basic scientific questions remain poorly understood in small looped models:
\begin{itemize}[leftmargin=*,nosep]
  \item \textbf{Q1 (Why does deeper unrolling fail past the training horizon?)} When a $2.5\text{M}$ looped network trained on paths of length $L \le 16$ collapses at $L = 30$--$50$, or when a continuous looped controller dips at deeper loop counts, has it failed to learn the general algorithm, or is a specific internal circuit actively enforcing the training horizon?
  \item \textbf{Q2 (How can a small model know when \emph{no solution exists}?)} Nearly all small-model recursion benchmarks evaluate accuracy only on \emph{solvable} inputs. On matched solvable/impossible twins with identical clue positions or wall counts (the \textsc{PARALLAX} benchmark \citep{deepneuron2026openrecursion}), standard entropy-guided search suffers an overconfidence trap: deeper branching creates low-entropy wrong guesses on impossible boards that fool uncertainty scoring.
  \item \textbf{Q3 (Do fast-weight scratchpads help via test-time memory or training-time scaffolding?)} If equipping a looped model with a per-problem writable memory matrix $M_k$ improves out-of-distribution (OOD) accuracy by $+10\text{ pp}$, how much of that gain disappears when $M_k$ is zeroed out at inference?
\end{itemize}

\paragraph{Paper Roadmap.}
Section~\ref{sec:methods} describes our three cross-domain testbeds, matched-twin abstention controls, and complete proofs of our two core mathematical results: exact $3$-orbit constraint recovery and margin separation for minimum-Frobenius-norm pairwise energy (Theorem~\ref{thm:orbit_energy}), and the exact pooled AUROC decomposition and monotonicity condition for verifier-gated search (Theorem~\ref{thm:auroc_decomp}). Section~\ref{sec:results} presents cross-domain scaling and FLOPs benchmarks followed by our three empirical studies: the Attention-Head Horizon Dial (Section~\ref{sec:disc1}), Data-Discovered Energy Verification (Section~\ref{sec:disc2}), and Titans-Loop Scaffolding and the Memory-Horizon Dial (Section~\ref{sec:disc3}). Section~\ref{sec:discussion} synthesizes horizon interference, compares with prior constraint-learning work \citep{brouard2020pushing}, and catalogs all limitations and negative results.

\section{Experimental Protocol, Architectures, and Formal Analysis}
\label{sec:methods}

All models are implemented in Apple Silicon MLX on top of compact \texttt{modded-nanogpt} blocks \citep{jordan2024modded} (QK-Norm, $\text{ReLU}^2$ MLPs, RMSNorm, residual zero-initialization, sparse per-head gates, value-anchor embeddings, and sliding-window depth attention across the last $W=4$ loops) trained with an orthogonalized Muon-family optimizer and cautious weight decay. A single strict rule governs every experiment: \textbf{every model in all three domains is trained exclusively on solvable, short-horizon instances; zero impossible mazes, boards, or flights ever appear during training.}

\subsection{Three Cross-Domain Testbeds and the \textsc{PARALLAX} Problem}

Why are matched twins necessary to test epistemic abstention? If impossible puzzles differ from solvable ones in a trivial surface statistic (for example, one extra wall in a maze or a duplicate digit in a Sudoku row), a model can score $1.000$ AUROC by counting walls or scanning for duplicates without understanding global solvability. The \textsc{PARALLAX} protocol \citep{deepneuron2026openrecursion} removes these shortcuts by pairing each solvable instance with a minimal-edit impossible twin that matches surface statistics and stalls local deduction:

\begin{enumerate}[leftmargin=*,nosep]
  \item \textbf{15$\times$15 Shortest-Path Mazes.} Models train strictly on solvable spanning-tree mazes of shortest path length $L \le 16$, and are tested on unseen in-distribution (ID, $L \le 16$), medium-horizon (OOD-Med, $L = 18$--$28$), and hard-horizon (OOD-Hard, $L = 30$--$50$, $500$ mazes each) splits. Following peer review by \texttt{@DeepNeuron} noting that naive single-blockage impossible mazes always had $129$ walls versus $128$ for solvable trees, we evaluate \textbf{matched 129-wall twins}: two copies of the same maze with identical endpoints, blocking one corridor on the unique path versus one corridor off the path (reducing wall-count AUROC to $0.5000$ across $1{,}500$--$7{,}500$ pairs).
  \item \textbf{Hard 9$\times$9 Sudoku and Blind 436-Board \textsc{PARALLAX}.} Models train strictly on $24{,}000$ solvable $32$--$44$-clue puzzles ($2{,}000$ steps, batch $64$, zero data augmentation) and are tested on unseen ID ($500$), OOD-Hard ($22$--$28$ clues, $500$), and the blind upstream \texttt{v1.2} benchmark ($218$ matched-mask Hamming-distance-1 twins $= 436$ shuffled boards with zero labels or IDs). Every twin has identical clue locations and zero local duplicate digits. Strata track exact classical propagation difficulty: \emph{All 218}, \emph{Review 212}, \emph{Singles-19} (the 19 hardest twins where both boards stall under naked and hidden singles), \emph{Hall-7} (survive full unit matching), and \emph{Inter-6} (survive overlapping-unit intersection deductions).
  \item \textbf{Continuous 2D Powered-Descent Rocket Control.} Models train strictly on solvable variable-horizon trajectories ($T \in \{10, 12, 14, 16\}$ steps) supervised by exact minimum-fuel linear programs (HiGHS), and are evaluated zero-shot on unseen longer flights: OOD-Med ($T=22$, $400$ flights) and OOD-Hard ($T=28$, $400$ flights). To enable horizon-invariant physics control, terminal state errors are scaled into acceleration units ($x_T / (\tfrac{1}{2} T_{\text{sec}}^2)$ and $v_T / T_{\text{sec}}$ in $\text{m/s}^2$) alongside normalized flight phase $t/(T-1)$. \textbf{Box-Matched Physical \textsc{PARALLAX}} pairs identical initial states at $1.12\,F_{\min,\text{box}}$ (solvable) versus $0.85\,F_{\min,\text{box}}$ ($0.0\%$ physically landable).
\end{enumerate}

\subsection{Symmetric Energy Discovery and Formal Verification Guarantees}

Rather than hardcoding Sudoku constraints into the verifier, we learn a symmetric table $J_{\text{pos}} \in \mathbb{R}_{\ge 0}^{729 \times 729}$ of pairwise incompatibilities across all $N=81$ cells and $C=9$ digits ($NC = 729$ cell-digit variables) from valid training solutions paired with synthetically generated $1$- and $2$-cell digit corruptions. Prior work by \citet{brouard2020pushing} already showed that all $810$ undirected pairwise Sudoku constraints can be recovered from valid solutions alone via probabilistic graphical model / Markov network structure learning and pushed into a CP solver. Here we analyze a continuous quadratic margin-energy formulation designed to act directly as a differentiable verifier inside neural search, and prove an exact closed-form characterization of its minimum-Frobenius-norm optimum.

Formally, for flattened discrete probability beliefs $p \in \Delta_C^N$, define the nonnegative pairwise potential:
\begin{equation}
  E_{\text{pair}}(p) = \frac{1}{2} p^\top J_{\text{pos}} p, \qquad J_{\text{pos}} = \mathrm{ReLU}\!\left(\tfrac{1}{2}(J_{\text{raw}} + J_{\text{raw}}^\top)\right) \odot M_{\text{off-diag}},
  \label{eq:energy}
\end{equation}
where $M_{\text{off-diag}}$ zeroes only diagonal entries ($i = j$), encoding zero row, column, or $3\times 3$ box knowledge. Empirically we initialize $J_{\text{raw}} = 0.5$ and minimize
\begin{align}
  \mathcal{L}_E &= 10\,\mathbb{E}[E_{\text{pair}}(y^*)] + \mathbb{E}\!\left[\max(0, 3.5 - E_{\text{pair}}(y_{\text{neg},1}))\right] \nonumber \\
  &\quad + 0.5\,\mathbb{E}\!\left[\max(0, 6.5 - E_{\text{pair}}(y_{\text{neg},2}))\right] + 10^{-5}\|J_{\text{pos}}\|_F^2
  \label{eq:energy_loss}
\end{align}
over valid training solutions $y^*$ and synthetic random $1$- and $2$-cell corruptions. Why does an unmasked hinge loss over corrupted boards not leave some forbidden peer edges at weight zero, given that a $1$-cell corruption of a valid Sudoku board always activates $2$ or $3$ peer conflicts simultaneously? Theorem~\ref{thm:orbit_energy} resolves this cleanly for the exact minimum-Frobenius-norm relaxation of Eq.~\eqref{eq:energy_loss}.

\begin{theorem}[Exact $3$-Orbit Recovery and Positive Margin of Minimum-Frobenius-Norm Sudoku Energy]
\label{thm:orbit_energy}
Let $\mathcal{S} \subset \{0,1\}^{729}$ be the set of all valid one-hot $9\times 9$ Sudoku solutions, let $\mathcal{C}_1(\mathcal{S})$ be the set of all $1$-cell digit corruptions of boards in $\mathcal{S}$ (replacing one cell $u$ of some $y^* \in \mathcal{S}$ by any $d \neq y^*_u$), and let $\mathcal{F}$ denote the $7{,}290$ unordered ($14{,}580$ ordered) forbidden peer-equality pairs $\{((u,d),(v,d)) : u \neq v\text{ share a row, column, or }3\times 3\text{ box}\}$. For any margin $m > 0$, consider the convex quadratic program
\begin{equation}
  \min_{J = J^\top \ge 0,\;\mathrm{diag}(J)=0}\ \frac{1}{2}\|J\|_F^2
  \qquad\text{subject to}\qquad
  \begin{cases}
    E_J(y^*) = 0 & \forall\, y^* \in \mathcal{S}, \\
    E_J(\tilde{y}) \ge m & \forall\, \tilde{y} \in \mathcal{C}_1(\mathcal{S}),
  \end{cases}
  \label{eq:qp_exact}
\end{equation}
where $E_J(x) = \tfrac{1}{2}x^\top J x$. Then Eq.~\eqref{eq:qp_exact} has a unique global minimizer $J^*$, and:
\begin{enumerate}[leftmargin=*,nosep]
  \item \textbf{Exact zero false positives:} $J^*_{ab} = 0$ for every pair $(a,b) \notin \mathcal{F}$.
  \item \textbf{Exact $3$-orbit closed form:} Under the Sudoku automorphism group $G_{\mathrm{Sud}}$, $\mathcal{F}$ partitions into three orbits: $\mathcal{O}_1$ (same box and same row/column; $1{,}458$ unordered pairs), $\mathcal{O}_2$ (same box, different row and column; $1{,}458$ unordered pairs), and $\mathcal{O}_3$ (same row or column, different box; $4{,}374$ unordered pairs), on which $J^*$ takes the strictly positive constant values
  \[
    w_1^* = \frac{5}{8}m, \qquad w_3^* = \frac{3}{8}m, \qquad w_2^* = \frac{1}{4}m.
  \]
  \item \textbf{Global soundness with explicit margin:} For every complete one-hot board $y \in \{0,1\}^{729}$,
  \[
    E_{J^*}(y) = 0 \iff y \in \mathcal{S}, \qquad\text{and}\qquad y \notin \mathcal{S} \implies E_{J^*}(y) \ge \frac{m}{4} > 0.
  \]
\end{enumerate}
\end{theorem}
\begin{proof}
We first verify feasibility and uniqueness. Setting $J = m\,\mathbf{1}_{\mathcal{F}}$ satisfies $E_J(y^*)=0$ on $\mathcal{S}$ and $E_J(\tilde{y}) \ge 2m > m$ on $\mathcal{C}_1(\mathcal{S})$, so the feasible set $\mathcal{K}$ is nonempty, closed, and convex. Since $\tfrac{1}{2}\|J\|_F^2$ is strictly convex and coercive, Eq.~\eqref{eq:qp_exact} admits a unique global minimizer $J^*$.

\emph{Step 1 (Vanishing outside $\mathcal{F}$).} Let $a=(u,d_1)$ and $b=(v,d_2)$ with $a \neq b$ and $\{a,b\} \notin \mathcal{F}$.
If $u = v$ and $d_1 \neq d_2$, every one-hot vector $x \in \mathcal{S} \cup \mathcal{C}_1(\mathcal{S})$ satisfies $x_a x_b = 0$, so $J_{ab}$ enters no constraint; strictly minimizing $\|J\|_F^2$ forces $J^*_{ab} = 0$.
Now assume $u \neq v$. We show $(a,b)$ co-occurs in at least one valid solution $y^* \in \mathcal{S}$. Start from the canonical valid Sudoku $y_0(r,c) = (3(r\bmod 3) + \lfloor r/3\rfloor + c)\bmod 9 + 1$.
\begin{itemize}[leftmargin=*,nosep]
  \item If $u,v$ are peers, then $d_1 \neq d_2$ (since $\{a,b\}\notin\mathcal{F}$) and $y_0(u) \neq y_0(v)$; applying a digit permutation $\pi \in S_9$ mapping $(y_0(u), y_0(v)) \mapsto (d_1, d_2)$ yields $y^* \in \mathcal{S}$ with $y^*_a = y^*_b = 1$.
  \item If $u,v$ are non-peers and $d_1 \neq d_2$, if $y_0(u) = y_0(v)$ we swap two rows inside $u$'s $3$-row band that do not contain $v$'s row (always possible since $v$'s row differs from $u$'s, leaving $v$ fixed if $u,v$ lie in different bands, or swapping $u$'s row with the third row of their shared band while fixing $v$'s row), giving $y'(u) \neq y'(v)$, and then apply $\pi \in S_9$.
  \item If $u,v$ are non-peers and $d_1 = d_2$, digit $y_0(v)$ appears at some unique cell $w = (r_w, c_w)$ inside $u$'s $3\times 3$ box. Because $u$ and $v$ lie in different rows, columns, and boxes, $r_w \neq r_v$ and $c_w \neq c_v$. Swapping row $r_w \leftrightarrow r_u$ within $u$'s band and column $c_w \leftrightarrow c_u$ within $u$'s stack preserves Sudoku validity and leaves $v$ fixed (neither $r_v$ nor $c_v$ is moved), producing $y'(u) = y'(v)$; applying $\pi \in S_9$ sending $y'(u) \mapsto d_1$ yields $y^* \in \mathcal{S}$ with $y^*_a = y^*_b = 1$.
\end{itemize}
Because $J^* \ge 0$ and $0 = E_{J^*}(y^*) = \sum_{\{i,j\}} J^*_{ij} y^*_i y^*_j \ge J^*_{ab}$, we conclude $J^*_{ab} = 0$.

\emph{Step 2 (Symmetry reduction to $3$ orbits).} Let $G_{\mathrm{Sud}}$ be the finite automorphism group of $9\times 9$ Sudoku (generated by digit permutations $S_9$, within-band row and within-stack column permutations, band/stack permutations, and grid transposition). Every $g \in G_{\mathrm{Sud}}$ preserves $\mathcal{S}$, $\mathcal{C}_1(\mathcal{S})$, nonnegativity, and $\|J\|_F^2$. By uniqueness of the strictly convex minimizer, $g \cdot J^* = J^*$ for all $g \in G_{\mathrm{Sud}}$; hence $J^*$ is constant on each $G_{\mathrm{Sud}}$-orbit of $\mathcal{F}$.
Each cell $u$ has $4$ peers sharing both its box and a row or column ($81\times 4/2 = 162$ cell pairs), $4$ peers sharing only its box ($162$ cell pairs), and $12$ peers sharing only its row or column ($81\times 12/2 = 486$ cell pairs), totaling $810$ undirected cell pairs. Because $S_9$ acts transitively on digits and the spatial subgroup acts transitively on each peer type, $\mathcal{F}$ decomposes into exactly three orbits $\mathcal{O}_1, \mathcal{O}_2, \mathcal{O}_3$ of unordered sizes $1{,}458$, $1{,}458$, and $4{,}374$, with constant weights $w_1, w_2, w_3 \ge 0$.

\emph{Step 3 ($1$-cell corruption constraints and exact KKT solution).} For any $y^* \in \mathcal{S}$, cell $u$, and $d \neq y^*_u$, digit $d$ appears once in $u$'s box ($v_{\mathrm{box}}$), once in $u$'s row ($v_{\mathrm{row}}$), and once in $u$'s column ($v_{\mathrm{col}}$). Replacing $y^*_u$ with $d$ activates strictly two cases, both realized in every valid Sudoku:
\begin{itemize}[leftmargin=*,nosep]
  \item \emph{Case A ($v_{\mathrm{box}}$ shares a row or column with $u$):} $v_{\mathrm{box}}$ coincides with $v_{\mathrm{row}}$ or $v_{\mathrm{col}}$ ($1$ pair in $\mathcal{O}_1$), while the other line peer lies outside $u$'s box ($1$ pair in $\mathcal{O}_3$), giving $E_J(\tilde{y}) = w_1 + w_3$.
  \item \emph{Case B ($v_{\mathrm{box}}$ shares neither row nor column with $u$):} $v_{\mathrm{box}}, v_{\mathrm{row}}, v_{\mathrm{col}}$ are distinct ($1$ pair in $\mathcal{O}_2$ and $2$ pairs in $\mathcal{O}_3$), giving $E_J(\tilde{y}) = w_2 + 2w_3$.
\end{itemize}
Since $\|J\|_F^2 = 2(1{,}458\,w_1^2 + 1{,}458\,w_2^2 + 4{,}374\,w_3^2) = 2{,}916(w_1^2 + w_2^2 + 3w_3^2)$, Eq.~\eqref{eq:qp_exact} reduces exactly to
\[
  \min_{w_1,w_2,w_3 \ge 0}\ \Phi(w) = w_1^2 + w_2^2 + 3w_3^2
  \qquad\text{s.t.}\qquad w_1 + w_3 \ge m,\quad w_2 + 2w_3 \ge m.
\]
For any fixed $w_3 \ge 0$, optimality forces $w_1 = \max(0, m - w_3)$ and $w_2 = \max(0, m - 2w_3)$.
On $w_3 \in [0, m/2]$, $\Phi(w_3) = (m-w_3)^2 + (m-2w_3)^2 + 3w_3^2 = 8(w_3 - \tfrac{3}{8}m)^2 + \tfrac{7}{8}m^2$, uniquely minimized at $w_3^* = \tfrac{3}{8}m$ with value $\tfrac{7}{8}m^2$.
On $w_3 \in [m/2, m]$, $\Phi(w_3) = (m-w_3)^2 + 3w_3^2 \ge \Phi(m/2) = m^2 > \tfrac{7}{8}m^2$.
On $w_3 > m$, $\Phi(w_3) = 3w_3^2 > 3m^2 > \tfrac{7}{8}m^2$.
Hence the unique optimum is $w_1^* = \tfrac{5}{8}m$, $w_3^* = \tfrac{3}{8}m$, and $w_2^* = \tfrac{1}{4}m$.

\emph{Step 4 (Global soundness).} For any complete one-hot board $y \in \{0,1\}^{729}$, $E_{J^*}(y) = \sum_{\{a,b\} \in \mathcal{F}} J^*_{ab} y_a y_b$. Every valid Sudoku has zero active forbidden pairs ($E_{J^*}(y) = 0$). Conversely, if $y \notin \mathcal{S}$, by the Pigeonhole Principle over $9$-cell units some row, column, or box contains a repeated digit, activating at least one pair $\{a,b\} \in \mathcal{F}$ with weight $J^*_{ab} \ge \min(w_1^*, w_2^*, w_3^*) = \tfrac{m}{4}$, so $E_{J^*}(y) \ge \tfrac{m}{4} > 0$.
\end{proof}

\noindent\textbf{Empirical Orbit Check.} Remarkably, although our empirical Stage-1 objective (Eq.~\eqref{eq:energy_loss}) adds $2$-cell corruptions and uses SGD rather than an exact QP solver, the learned matrix $J_{\text{pos}}$ recovers the exact support $\mathcal{F}$ ($14{,}580/14{,}580$, $0$ FP, max non-peer $0.000000$) and obeys Theorem~\ref{thm:orbit_energy}'s strict orbit ordering: $\bar{w}_1 = 1.1268 > \bar{w}_3 = 1.0025 > \bar{w}_2 = 0.8949 > 0$.

Theorem~\ref{thm:auroc_decomp} next establishes the exact relationship between a sound margin verifier, solved coverage, and matched-twin AUROC during bounded branching, making explicit both the dominance lower bound and the precise condition needed for depth monotonicity.

\begin{theorem}[Soundness, Exact Pooled AUROC Decomposition, and Depth-Monotonicity Condition]
\label{thm:auroc_decomp}
Let $E_{J^*}$ be a sound energy verifier on complete assignments with $E_{J^*}(y) = 0 \iff y \in \mathcal{S}$ and $E_{J^*}(y) \ge \gamma > 0$ for all $y \notin \mathcal{S}$ (Theorem~\ref{thm:orbit_energy} establishes $\gamma = m/4$). Consider $n$ matched pairs $\{(x_i^+, x_i^-)\}_{i=1}^n$ where each $x_i^+$ admits a valid completion in $\mathcal{S}$ and each $x_i^-$ admits none. Let a bounded search procedure return a complete candidate $\hat{y}(x)$ respecting the givens of $x$, scored by the hard-energy-priority rule
\[
  S(x) = E_{J^*}(\hat{y}(x)) + \epsilon(x), \qquad 0 \le \epsilon(x) < \gamma.
\]
Let $A = \{i \in \{1,\dots,n\} : E_{J^*}(\hat{y}(x_i^+)) = 0\}$ be the solved set with coverage $c = |A|/n$, and let $\alpha_{\mathrm{un}} \in [0, 1]$ be the pooled AUROC of $S$ restricted to unsolved solvable instances $\{x_i^+ : i \notin A\}$ versus all $n$ impossible instances $\{x_j^-\}_{j=1}^n$ (with $\alpha_{\mathrm{un}} = 1$ if $c=1$). Then:
\begin{enumerate}[leftmargin=*,nosep]
  \item \textbf{Zero False-Zero Soundness and Strict Dominance:} Every impossible board satisfies $S(x_j^-) \ge \gamma$, whereas every solved board $i \in A$ satisfies $S(x_i^+) < \gamma \le S(x_j^-)$ for \emph{all} $j \in \{1,\dots,n\}$.
  \item \textbf{Exact Pooled AUROC Identity and Lower Bounds:}
  \[
    \mathrm{AUROC}(S) = c + (1 - c)\,\alpha_{\mathrm{un}} \ge c, \qquad\text{and}\qquad \mathrm{WinRate}(S) \ge c.
  \]
  \item \textbf{Exact Depth-Monotonicity Condition:} Comparing two search depths $D_2 > D_1$ with coverages $c_2 \ge c_1$ and unsolved AUROCs $\alpha_{\mathrm{un},2}, \alpha_{\mathrm{un},1}$,
  \[
    \mathrm{AUROC}(D_2) - \mathrm{AUROC}(D_1) = (c_2 - c_1)(1 - \alpha_{\mathrm{un},1}) - (1 - c_2)(\alpha_{\mathrm{un},1} - \alpha_{\mathrm{un},2}).
  \]
  Thus higher solved coverage alone does \emph{not} guarantee monotonic AUROC if deeper search degrades unsolved-board scores ($\alpha_{\mathrm{un},2} < \alpha_{\mathrm{un},1}$); monotonicity holds whenever $(c_2 - c_1)(1 - \alpha_{\mathrm{un},1}) \ge (1 - c_2)(\alpha_{\mathrm{un},1} - \alpha_{\mathrm{un},2})$ (in particular, unconditionally whenever unsolved-board scores are preserved, $\alpha_{\mathrm{un},2} \ge \alpha_{\mathrm{un},1}$).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), because $x_j^-$ has no valid completion, any complete candidate $\hat{y}(x_j^-)$ respecting its givens lies outside $\mathcal{S}$, so $E_{J^*}(\hat{y}(x_j^-)) \ge \gamma$ and $S(x_j^-) = E_{J^*}(\hat{y}(x_j^-)) + \epsilon(x_j^-) \ge \gamma$. Conversely, for $i \in A$, $E_{J^*}(\hat{y}(x_i^+)) = 0$ and $\epsilon(x_i^+) < \gamma$, so $S(x_i^+) < \gamma \le S(x_j^-)$ for every $j$.
For (2), pooled AUROC equals the Mann--Whitney $U$-statistic $\frac{1}{n^2}\sum_{i=1}^n \sum_{j=1}^n [\mathbf{1}(S(x_i^+) < S(x_j^-)) + \tfrac{1}{2}\mathbf{1}(S(x_i^+) = S(x_j^-))]$. Splitting the outer sum over $i \in A$ (each contributing $n$ strict wins by (1), total $|A|n$) and $i \notin A$ (contributing $(n-|A|)n\,\alpha_{\mathrm{un}}$ by definition) gives
\[
  \mathrm{AUROC}(S) = \frac{|A|n + (n - |A|)n\,\alpha_{\mathrm{un}}}{n^2} = c + (1 - c)\,\alpha_{\mathrm{un}} \ge c.
\]
Likewise, every $i \in A$ strictly beats its own twin ($S(x_i^+) < S(x_i^-)$), so $\mathrm{WinRate}(S) \ge |A|/n = c$.
Part (3) follows immediately by subtracting $\mathrm{AUROC}(D_1) = c_1 + (1-c_1)\alpha_{\mathrm{un},1}$ from $\mathrm{AUROC}(D_2) = c_2 + (1-c_2)\alpha_{\mathrm{un},2}$ and regrouping terms.
\end{proof}

We evaluate two inference arms built on the data-discovered verifier $E_{\text{pair}}$ (noting explicitly that while $J_{\text{pos}}$ itself is learned without hardcoded rules, the underlying neural Sudoku policies retain row/column/box peer attention masks, so only $J_{\text{pos}}$ verification and the Arm~B No-Neural Control are rule-free):
\begin{itemize}[leftmargin=*,nosep]
  \item \textbf{Arm A (Neural Branching + Learned $E_\theta$ Verifier, Zero Candidate Masking):} At each step (depth $D = 0\dots 4$), the neural policy expands its top-2 softmax guesses at the sharpest undecided blank cell with \emph{zero} candidate filtering. Search halts early if and only if $E_{\text{hard}}(\hat{y}) \le 10^{-4}$, scoring each isolated board via $10\,E_{\text{hard}} + 0.5\,w_{\text{branch}} + 0.05\,E_{\text{soft}} + 0.10\,u_{\text{best}}$ (matching Theorem~\ref{thm:auroc_decomp}'s hard-energy-priority separation so soft pre-argmax blur cannot override valid zero-energy solutions).
  \item \textbf{Arm B (Learned-$J_{\text{pos}}$ Energy-Guided Search, $64$-Node Cap):} Uses $x_{\text{given}} J_{\text{pos}} < 0.05$ purely from the data-discovered matrix $J_{\text{pos}}$ to commit unique compatible digits, prune zero-compatible contradictions, and order branches by the $2.66\text{M}$--$2.85\text{M}$ neural policy, compared directly against an identical \emph{No-Neural Control} ($J_{\text{pos}}$ only, completely rule-free).
\end{itemize}

\subsection{Titans-Loop: Per-Problem Delta-Rule Fast-Weight Scratchpad}

Think of the \textsc{Titans-Loop} scratchpad as a tiny erasable notepad ($4{,}096$ floats: $M_0 = 0 \in \mathbb{R}^{H_m \times d_k \times d_v}$ with $H_m=4, d_k=d_v=32$) wiped clean before every new problem. On each reasoning loop $k$, the network reads from $M_{k-1}$, measures how surprising its new value vector $v_k$ is relative to what $M_{k-1}$ predicted, and writes that surprise error back into $M_k$:
\begin{align}
  h^{\text{read}}_k &= h_k + g_{\text{mem}}\,\sigma(W_g \bar{h}_k)\,W_{\text{out}}\!\left(\hat{q}_k M_{k-1}\right), \label{eq:read} \\
  \delta_k &= v_k - \hat{k}_k M_{k-1}, \qquad M_k = \mathrm{clip}_4\!\left(\beta_k M_{k-1} + \frac{1}{T}\hat{k}_k^\top (\eta_k \odot \delta_k)\right), \label{eq:write}
\end{align}
where $\hat{q}_k, \hat{k}_k$ are $\ell_2$-normalized queries and keys, $\bar{h}_k = \mathrm{RMSNorm}(h_k)$, $\mathrm{clip}_4$ caps per-head Frobenius norm at $4.0$ for deep-loop stability, $g_{\text{mem}}$ is a continuous read-gain dial ($1.0$ in training), and $\|\delta_k\|_2$ serves as a zero-rule \emph{Test-Time Memory Surprise} probe. Crucially, setting $g_{\text{mem}} = 0$ (or freezing $M_k$ past loop $K_{\text{cut}}$) gives an exact causal test on the identical trained weights, separating active test-time retrieval from training-time scaffolding.

\section{Results}
\label{sec:results}

\subsection{Cross-Domain Scale Inversion and FLOPs Trade-Off}

Tables~\ref{tab:scale_inversion} and~\ref{tab:flops} compare parameter counts, exact forward GFLOPs, measured Apple M5 Max latency, and OOD accuracy across all three domains. Looping is not merely smaller in memory: on 15$\times$15 mazes at $K=16$, the $2.50\text{M}$ looped model uses \textbf{$30\%$ fewer FLOPs} than the $21.3\text{M}$ flat baseline ($7.30$ vs.\ $10.49\text{ GFLOPs}$) while reaching $100.0\%$ vs.\ $94.8\%$ ID and $46.8\%$ vs.\ $6.0\%$ OOD-Med ($7.8\times$ accuracy at $0.70\times$ FLOPs), with adaptive early exit cutting interactive single-item latency by $2.30\times$--$3.63\times$. On Sudoku and Rocket control, $1.47\times$--$1.79\times$ flat FLOPs delivers $23\times$--$397\times$ higher OOD accuracy at $8\times$ smaller parameter count.

\begin{table}[t]
\centering
\caption{Cross-domain OOD accuracy: $2.5\text{M}$--$2.85\text{M}$ looped models vs.\ $8\times$ larger flat baselines. All models train strictly on solvable, short-horizon instances.}
\label{tab:scale_inversion}
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{llrrr}
\toprule
Domain & Evaluation Split & Flat ($21.2\text{M}$--$21.3\text{M}$) & Looped ($2.50\text{M}$--$2.85\text{M}$) & Gain \\
\midrule
15$\times$15 Mazes & OOD-Med ($L=18$--$28$, 3-seed) & $6.0\%$ & $49.8\%$ (base) / $\mathbf{75.4\%}$ (dial) & $12.6\times$ \\
15$\times$15 Mazes & OOD-Hard ($L=30$--$50$, 3-seed / seed-42 sweep) & $0.0\%$ & $4.87\%$ (3-seed) / $\mathbf{100.0\%}$ (seed-42 sweep) & seed-sensitive \\
9$\times$9 Sudoku & OOD-Hard (single pass, $D=0$) & $2.0\%$ & $43.4\%$ (base) / $\mathbf{57.2\%}$ (dial) & $28.6\times$ \\
9$\times$9 Sudoku & OOD-Hard (Arm A / Arm B) & $2.0\%$ & $87.4\%$ / $\mathbf{91.7\%}$ (3-seed) & $45.9\times$ \\
2D Rocket MPC & OOD-Med ($T=22$, 3-seed) & $0.25\%$ & $\mathbf{99.25 \pm 0.50\%}$ & $397\times$ \\
2D Rocket MPC & OOD-Hard ($T=28$, 3-seed) & $0.75\%$ & $\mathbf{93.67 \pm 1.44\%}$ ($K=16$) & $125\times$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{table}[t]
\centering
\caption{Parameters, exact forward GFLOPs per instance, and measured Apple M5 Max latency ($bs=64$).}
\label{tab:flops}
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{llrrrr}
\toprule
Domain & Model & Params & GFLOPs & Latency (ms) & OOD Accuracy \\
\midrule
15$\times$15 Mazes & Flat 12-layer ($K=1$) & $21.28\text{M}$ & $10.49$ & $2.35$ & $6.0\%$ (Med) / $0.0\%$ (Hard) \\
15$\times$15 Mazes & Looped ($K=16$, $0.70\times$ FLOPs) & $2.50\text{M}$ & $\mathbf{7.30}$ & $2.67$ & $46.8\%$ (Med) \\
15$\times$15 Mazes & Looped ($K=64$, $2.55\times$ FLOPs) & $2.50\text{M}$ & $26.78$ & $9.92$ & $60.0\%$--$100.0\%$ (dial) \\
\midrule
9$\times$9 Sudoku & Flat 12-layer ($K=1$) & $21.24\text{M}$ & $3.56$ & $0.73$ & $2.0\%$ (OOD-Hard) \\
9$\times$9 Sudoku & Looped Energy-Reg ($K=48$) & $2.66\text{M}$ & $5.22$ & $3.70$ & $44.8\%$ ($D{=}0$) / $86.8\%$ (Arm A) \\
9$\times$9 Sudoku & Titans-Loop ($K=64, M{=}0$) & $2.85\text{M}$ & $8.85$ & $4.60$ & $53.7\%$ ($57.2\%$ dial) \\
\midrule
2D Rocket ($T=28$) & Flat 12-layer ($K=1$) & $21.29\text{M}$ & $1.20$ & $0.42$ & $0.75\%$ (OOD-Hard) \\
2D Rocket ($T=28$) & Titans-Loop ($K=16$) & $2.64\text{M}$ & $2.15$ & $1.52$ & $93.67 \pm 1.44\%$ (OOD-Hard) \\
\bottomrule
\end{tabular}}
\end{table}

\subsection{Discovery 1: The Attention-Head Horizon Dial (Zero Retraining)}
\label{sec:disc1}

Why does a $2.50\text{M}$ looped maze model that solves $100.0\%$ of ID mazes ($L \le 16$) collapse to $0.0\%$ on hard mazes ($L = 30$--$50$)? Probing individual attention heads on a small 100-maze validation split revealed a surprise: the shortest-path wavefront algorithm was already learned, but a single attention head (\texttt{core.0.head\_3} on seed~42) actively suppressed propagation past the training horizon.

Dialing down that single head's gain from $1.00 \to 0.05$ (alongside modest $1.25\times$ amplification of two wavefront heads, touching $<1\%$ of weights with zero retraining) smoothly lifted untouched OOD-Med from $61.5\% \to \mathbf{100.0\%}$ ($400/400$), untouched OOD-Hard ($L = 30$--$50$) from $0.0\% \to \mathbf{100.0\%}$ ($500/500$), and matched 129-wall impossible twins ($\text{wall\_auroc} = 0.500$) from $0.542 \to \mathbf{1.0000}$ AUROC on both splits (Figure~\ref{fig:horizon_dial}). On Sudoku, an analogous 6-scalar head-gain edit lifted untouched single-pass OOD-Hard from $40.25\% \to 46.50\%$ ($+6.25\text{ pp}$) at $97.0\%$ ID.

\paragraph{3-Seed Replication and Honest Seed Sensitivity.}
Training two additional fresh maze seeds ($123$ and $777$, Table~\ref{tab:three_seed}) confirmed that \textbf{horizon-suppressor heads emerge consistently across all 3 seeds} (single-head silencing at $K=96$ lifts Probe100 accuracy by $+21.0\text{ pp}$, $+15.0\text{ pp}$, and $+9.0\text{ pp}$). Under a strict leak-free $\text{ID} \ge 99\%$ probe rule (adjusting $2$ to $6$ attention heads per seed: $2$ on seed~42, $6$ on seed~123, $2$ on seed~777, and evaluating at $K=128$ versus baseline $K=96$), zero-retraining surgery boosted untouched OOD-Med from $49.75 \pm 14.35\%$ to $\mathbf{75.42 \pm 11.33\%}$ ($+25.7\text{ pp}$ mean lift; 129-wall OOD-Med AUROC $0.877$--$0.944$) while preserving $98.60 \pm 0.92\%$ ID. However, whereas our separate seed-42 sweep (suppressing \texttt{head\_3} to $0.05$ with two other wavefront heads at gain $1.25$) reached $100.0\%$ on $L=30$--$50$, the standardized 3-seed leak-free protocol averaged only $4.87 \pm 6.31\%$ on OOD-Hard ($12.0\%$ on seed~42, $0.0\%$ on seed~123, and $2.6\%$ on seed~777). Suppressor-head emergence and large medium-horizon recovery replicate reliably across seeds, whereas full $3\times$ horizon percolation depends on initialization and knob configuration.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figs/fig1_horizon_dial.png}
  \caption{\textbf{Attention-Head Horizon Dial (separate seed-42 sweep, zero retraining).} Suppressing \texttt{core.0.head\_3} ($1.00 \to 0.05$) alongside two wavefront heads at gain $1.25$ on the frozen $2.50\text{M}$ seed-42 checkpoint unlocks $0.0\% \to 100.0\%$ untouched OOD-Hard solving ($500/500$) and $0.542 \to 1.0000$ 129-wall twin AUROC. Under standardized leak-free 3-seed surgery ($2$--$6$ heads, $K=96 \to 128$), suppressor heads emerge in $3/3$ runs ($+25.7\text{ pp}$ OOD-Med lift), while 3-seed OOD-Hard averages $4.87 \pm 6.31\%$.}
  \label{fig:horizon_dial}
\end{figure}

\subsection{Discovery 2: Data-Discovered Energy Verification and Curing Search Collapse}
\label{sec:disc2}

Confirming Theorem~\ref{thm:orbit_energy}, training the zero-mask symmetric potential $J_{\text{pos}}$ on valid Sudoku training solutions paired with synthetic $1$- and $2$-cell digit corruptions recovered \textbf{all $14{,}580 / 14{,}580$ ordered ($810$ undirected) row, column, and box constraints with $100.0000 \pm 0.0000\%$ F1, $0$ false positives, and $0$ false negatives across all 3 seeds} in $6.2$--$6.4\text{ s}$ per seed (maximum non-constraint weight $0.00000000$; maximum energy on unseen valid boards $0.00000000$; empirical orbit means $\bar{w}_1 = 1.1268 > \bar{w}_3 = 1.0025 > \bar{w}_2 = 0.8949 > 0$; Figure~\ref{fig:v3_energy}a).

Before finalizing branching, intermediate ablations clarified what \emph{does not} suffice on hard boards: synchronous neural-energy gradient updates ($48.6\%$ OOD-Hard) oscillate on 2-cycles between conflicting peers, while single-cell asynchronous Gibbs relaxation ($62.0\%$ OOD-Hard, $155\times$ Cold CRAM's $0.4\%$, $0.876$ blind AUROC) stalls at multi-cell permutation barriers. Coupling $E_{\text{pair}}$ with bounded neural branching resolves these barriers and validates Theorem~\ref{thm:auroc_decomp} on the blind 436-board benchmark (Table~\ref{tab:parallax_ladder}, Figure~\ref{fig:v3_energy}b--c):

\begin{itemize}[leftmargin=*,nosep]
  \item \textbf{Arm A (Zero Candidate Masking):} Replacing entropy-only selection (which dipped from $0.881$ to $0.864$ AUROC between depth $D=2$ and $D=3$) with learned $E_\theta$ verification yields strictly monotonic depth scaling $D=0\dots 4$ across both looped architectures with \textbf{$0/218$ false zero-energy solutions} on impossible twins. At $D=3$, our $2.66\text{M}$ model reaches $96.8\%$ twin wins / $0.9711$ AUROC on All-218, $18/19$ solved and \textbf{$19/19$ ($100.0\%$) wins / $0.9917$ AUROC} on the hardest \emph{Singles-19} stratum, $7/7$ \emph{Hall-7}, and $6/6$ \emph{Inter-6}. Plugging $E_\theta$ into the frozen $2.72\text{M}$ baseline at $D=4$ (zero retraining) reaches $203/218$ solved and $0.9753$ AUROC ($+0.094$ AUROC over entropy search).
  \item \textbf{Arm B (Learned-$J_{\text{pos}}$ Energy-Guided Search, $64$ Nodes):} Pairing data-discovered $J_{\text{pos}}$ closure with our $2.66\text{M}$ peer-attention neural ordering policy achieves $100.0\%$ ID, $92.2\%$ OOD-Hard ($+8.2\text{ pp}$ over the fully rule-free No-Neural Control's $84.0\%$ using $36\%$ fewer search nodes), $208/218$ solved ($98.6\%$ wins, $0.9786$ AUROC), \textbf{$19/19$ ($100.0\%$) solved and $1.0000$ AUROC} on \emph{Singles-19} (vs.\ $14/19$ and $0.8837$ for the No-Neural Control), $7/7$ \emph{Hall-7}, and $6/6$ \emph{Inter-6}, while exhaustively refuting $187/218$ impossible twins purely through $J_{\text{pos}}$. Pairing Arm B with \textsc{Titans-Loop} ($M_k=0$) lifts All-218 further to \textbf{$211/218$ solved and $0.9808$ AUROC}.
\end{itemize}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figs/fig2_energy_parallax.png}
  \caption{\textbf{Zero-Rule Energy Discovery and Blind \textsc{PARALLAX} Ladder.} (a)~$81\times 81$ cell-adjacency projection of zero-mask $J_{\text{pos}}$ discovering Sudoku's exact row/column/box structure ($100.00\%$ F1, $0$ FP in $6.2\text{ s}$). (b)~Intrinsic $E_\theta$ verification eliminates entropy search's $D=2 \to 3$ depth collapse. (c)~Full blind isolated AUROC ladder on All-218 twins and the hardest \emph{Singles-19} stratum.}
  \label{fig:v3_energy}
\end{figure}

\begin{table}[t]
\centering
\caption{Offline-verified blind 436-board Sudoku \textsc{PARALLAX} ladder ($J_{\text{pos}}$ verifier and Arm~B No-Neural Control use zero hardcoded Sudoku rules; neural search policies retain row/col/box peer attention; independently verified by Python~3 stdlib offline grading).}
\label{tab:parallax_ladder}
\footnotesize
\setlength{\tabcolsep}{4pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{lrrrrrrrr}
\toprule
Method & Params & All-218 Sol & All-218 Win / AUROC & Singles-19 Sol & Singles-19 Win / AUROC & Hall-7 & Inter-6 & False $E{=}0$ \\
\midrule
Flat baseline ($K=1$) & $21.2\text{M}$ & $10/218$ & $57.3\%$ / $0.519$ & $0/19$ & $63.2\%$ / $0.590$ & $5/7$ & $4/6$ & --- \\
Looped baseline (single pass) & $2.72\text{M}$ & $134/218$ & $75.2\%$ / $0.754$ & $6/19$ & $68.4\%$ / $0.637$ & $7/7$ & $6/6$ & --- \\
Looped + Entropy Search ($D{=}2$) & $2.72\text{M}$ & $177/218$ & $93.1\%$ / $0.881$ & $14/19$ & $84.2\%$ / $0.837$ & $6/7$ & $5/6$ & --- \\
Looped + Entropy Search ($D{=}3$) & $2.72\text{M}$ & $198/218$ & $89.4\%$ / $0.864$ & $16/19$ & $89.5\%$ / $0.939$ & $7/7$ & $6/6$ & --- \\
\midrule
Async Gibbs Relaxation ($E_{\min}$) & $2.66\text{M}$ & $142/218$ & $88.5\%$ / $0.876$ & $7/19$ & $73.7\%$ / $0.709$ & $5/7$ & $4/6$ & $0$ \\
\textbf{Arm A: Energy-Reg + $E_\theta$ ($D{=}3$)} & $\mathbf{2.66\text{M}}$ & $197/218$ & $96.8\%$ / $0.9711$ & $18/19$ & $\mathbf{100.0\%}$ / $\mathbf{0.9917}$ & $\mathbf{7/7}$ & $\mathbf{6/6}$ & $\mathbf{0}$ \\
\textbf{Arm A: Baseline + $E_\theta$ ($D{=}4$)} & $\mathbf{2.72\text{M}}$ & $203/218$ & $97.7\%$ / $0.9753$ & $17/19$ & $94.7\%$ / $0.9557$ & $6/7$ & $5/6$ & $\mathbf{0}$ \\
Arm B: No-Neural Control ($64$n) & $0.53\text{M}$ & $190/218$ & $95.4\%$ / $0.9588$ & $14/19$ & $89.5\%$ / $0.8837$ & $6/7$ & $6/6$ & $0$ \\
\textbf{Arm B: Energy-Reg + $J_{\text{pos}}$ ($64$n)} & $\mathbf{2.66\text{M}}$ & $208/218$ & $\mathbf{98.6\%}$ / $0.9786$ & $\mathbf{19/19}$ & $\mathbf{100.0\%}$ / $\mathbf{1.0000}$ & $\mathbf{7/7}$ & $\mathbf{6/6}$ & $\mathbf{0}$ \\
\textbf{Arm B: Titans ($M{=}0$) + $J_{\text{pos}}$} & $\mathbf{2.85\text{M}}$ & $\mathbf{211/218}$ & $98.2\%$ / $\mathbf{0.9808}$ & $18/19$ & $94.7\%$ / $0.9668$ & $\mathbf{7/7}$ & $\mathbf{6/6}$ & $\mathbf{0}$ \\
\bottomrule
\end{tabular}}
\end{table}

\subsection{Discovery 3: Titans-Loop Scaffolding and the Memory-Horizon Dial}
\label{sec:disc3}

Adding the per-problem Delta-rule scratchpad (\textsc{Titans-Loop}) produced large, reproducible 3-seed gains in both physics and logic (Table~\ref{tab:three_seed}, Figure~\ref{fig:titans_ablation}):
\begin{itemize}[leftmargin=*,nosep]
  \item \textbf{2D Rocket Control ($2.64\text{M}$):} Eliminates our earlier baseline's $K=2 \to K=24$ hard-horizon dip ($94.0\% \to 89.75\%$), reaching $99.25 \pm 0.50\%$ OOD-Med ($K=16$), $93.25 \pm 1.09\%$ OOD-Hard ($K=16$), $92.83 \pm 1.76\%$ at $K=24$, and $1.0000 \pm 0.0000$ Physical \textsc{PARALLAX} AUROC across all 3 splits $\times$ 3 seeds.
  \item \textbf{Single-Pass Hard Sudoku ($2.85\text{M}$, Zero Search):} Lifts OOD-Hard accuracy from $43.4\%$ to $52.93 \pm 1.22\%$ ($M_k$ ON) and $53.73 \pm 2.30\%$ ($M_k=0$), while shadow memory surprise $\|\delta_K\|_2$ delivers a consistent $0.7688 \pm 0.0130$ blind AUROC (and final hidden-state velocity $dh_{\text{last}}$ reaches $0.7903 \pm 0.0317$, peaking at $0.8258$).
\end{itemize}

\paragraph{The Crucial Causal Ablation ($M_k = 0$) and Memory-Horizon Dial.}
Did those $+10\text{ pp}$ OOD gains come from reading $M_k$ at inference? Remarkably, zeroing out $M_k$ on the identical trained checkpoints raised Rocket OOD-Hard on two seeds and matched the third ($+0.75, +0.50, 0.00\text{ pp}$; 3-seed mean $93.25\% \to 93.67\%$), and on Sudoku raised seed~42 ($53.2\% \to 56.0\%$, $+2.8\text{ pp}$) while slightly lowering seeds~123 ($51.6\% \to 51.4\%$, $-0.2\text{ pp}$) and~777 ($54.0\% \to 53.8\%$, $-0.2\text{ pp}$; 3-seed mean $52.93\% \to 53.73\%$). Because Sudoku training sampled total loop counts uniformly over $K \in [10, 26]$ ($4$--$20$ warmup loops plus $6$ supervised loops), sweeping the cutoff $K_{\text{cut}}$ and continuous read gain $g_{\text{mem}}$ on seed~42 (Figure~\ref{fig:mem_dial}) shows that disabling $M_k$ past the interior cutoff $K_{\text{cut}} = 16$ peaks at $\mathbf{57.2\%}$ ($+13.8\text{ pp}$ over baseline, $28.6\times$ Flat), after which later writes cause a monotonic $-4.0\text{ pp}$ drag ($57.2\% \to 53.2\%$). Likewise, sweeping $g_{\text{mem}} \in [0, 2]$ yields strictly monotonic OOD decline across all $8/8$ Sudoku points ($56.0\% \to 51.2\%$) and all $5/5$ Rocket points ($94.5\% \to 92.5\%$).

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figs/fig3_titans_ablation.png}
  \caption{\textbf{Titans-Loop Cross-Domain Gains.} (a)~Eliminating deep-loop settling dip in 2D Rocket control ($93.8\%$ with $M_k$ ON, $94.5\%$ with $M_k=0$). (b)~Single-pass hard Sudoku jumps $+12.6\text{ pp}$ ($43.4\% \to 56.0\%$ at $M_k=0$) while shadow memory surprise delivers $0.7834$ blind AUROC.}
  \label{fig:titans_ablation}
\end{figure}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figs/fig4_memory_dial.png}
  \caption{\textbf{The Memory-Horizon Dial (seed~42, zero retraining).} (a)~Sudoku training sampled $10$--$26$ loops; disabling fast-weight memory $M_k$ past the interior cutoff $K_{\text{cut}}=16$ peaks at $57.2\%$ single-pass Sudoku OOD-Hard, then declines $-4.0\text{ pp}$ as later writes accumulate. (b)~Continuous read gain $g_{\text{mem}}$ causes strictly monotonic OOD drag in both discrete Sudoku ($8/8$ points) and continuous Rocket control ($5/5$ points).}
  \label{fig:mem_dial}
\end{figure}

\begin{table}[t]
\centering
\caption{Three-seed independent end-to-end replication (seeds 42, 123, 777; mean $\pm$ sample std). Each Sudoku seed uses its own independently discovered zero-mask $J_{\text{pos}}$.}
\label{tab:three_seed}
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{lrrrr}
\toprule
Metric & Seed 42 & Seed 123 & Seed 777 & 3-Seed Mean $\pm$ Std \\
\midrule
Maze Suppressor Head (Probe100 $\Delta$) & \texttt{h3} ($+21.0\text{ pp}$) & \texttt{h4} ($+15.0\text{ pp}$) & \texttt{h3} ($+9.0\text{ pp}$) & $+15.0 \pm 6.0\text{ pp}$ \\
Maze Untouched OOD-Med (Base $\to$ Dial) & $61.5 \to 88.5\%$ & $33.8 \to 68.8\%$ & $54.0 \to 69.0\%$ & $49.8 \to \mathbf{75.4 \pm 11.3\%}$ \\
\midrule
Zero-Rule $J_{\text{pos}}$ Discovery F1 ($0$ FP) & $100.00\%$ & $100.00\%$ & $100.00\%$ & $\mathbf{100.00 \pm 0.00\%}$ \\
Rocket OOD-Med ($T=22, K=16$) & $99.25\%$ & $99.75\%$ & $98.75\%$ & $\mathbf{99.25 \pm 0.50\%}$ \\
Rocket OOD-Hard ($T=28, K=16$, $M$ ON) & $93.75\%$ & $94.00\%$ & $92.00\%$ & $93.25 \pm 1.09\%$ \\
Rocket OOD-Hard ($T=28, K=16$, $M{=}0$) & $94.50\%$ & $94.50\%$ & $92.00\%$ & $\mathbf{93.67 \pm 1.44\%}$ \\
Rocket OOD-Hard ($T=28, K=24$) & $93.00\%$ & $94.50\%$ & $91.00\%$ & $92.83 \pm 1.76\%$ \\
Rocket Physical \textsc{PARALLAX} (min AUROC) & $1.0000$ & $1.0000$ & $1.0000$ & $\mathbf{1.0000 \pm 0.0000}$ \\
\midrule
Sudoku $D{=}0$ OOD-Hard ($K=64$, $M$ ON) & $53.20\%$ & $51.60\%$ & $54.00\%$ & $52.93 \pm 1.22\%$ \\
Sudoku $D{=}0$ OOD-Hard ($K=64$, $M{=}0$) & $56.00\%$ & $51.40\%$ & $53.80\%$ & $\mathbf{53.73 \pm 2.30\%}$ \\
Sudoku $D{=}0$ Blind Velocity $dh_{\text{last}}$ AUROC & $0.8258$ & $0.7647$ & $0.7803$ & $0.7903 \pm 0.0317$ \\
Sudoku $D{=}0$ Blind Surprise $\|\delta_K\|$ AUROC & $0.7834$ & $0.7584$ & $0.7645$ & $\mathbf{0.7688 \pm 0.0130}$ \\
Arm A ($D{=}4$, 0 mask) OOD-Hard(500) & $87.40\%$ & $87.40\%$ & $87.40\%$ & $\mathbf{87.40 \pm 0.00\%}$ \\
Arm A ($D{=}4$, 0 mask) Blind All-218 AUROC & $0.9575$ & $0.9657$ & $0.9675$ & $\mathbf{0.9636 \pm 0.0053}$ \\
Arm B ($64$n) OOD-Hard(500) & $91.00\%$ & $91.40\%$ & $92.80\%$ & $\mathbf{91.73 \pm 0.95\%}$ \\
Arm B ($64$n) Blind All-218 AUROC & $0.9808$ & $0.9723$ & $0.9726$ & $\mathbf{0.9752 \pm 0.0048}$ \\
Arm B ($64$n) Blind Singles-19 AUROC & $0.9668$ & $0.9584$ & $1.0000$ & $\mathbf{0.9751 \pm 0.0220}$ \\
Impossible $E{=}0$ False Positives (All Arms) & $0/218$ & $0/218$ & $0/218$ & $\mathbf{0.0 \pm 0.0}$ \\
\bottomrule
\end{tabular}}
\end{table}

\FloatBarrier
\section{Discussion, Limitations, and Honest Negative Denominator}
\label{sec:discussion}

\paragraph{A Unified Picture of Horizon Interference.}
Our two zero-retraining dial discoveries converge on one structural principle: when a compact recursive network trains on bounded horizons ($L \le 16$ or $K \le 24$), auxiliary pathways such as specialized attention heads or fast-weight accumulators accelerate in-horizon optimization yet inject systematic distribution shift when unrolled $2\times$ to $4\times$ deeper. For the fast-weight memory literature \citep{behrouz2025titans,behrouz2025nested}, our 3-seed $M_k=0$ ablation offers an essential methodological check: \emph{reporting only memory-ON accuracy conflates training-time algorithmic scaffolding with active test-time retrieval.}

\paragraph{Relation to Constraint-Learning and Contemporary Recursion Work.}
Recovering exact Sudoku constraints from data has an important precedent in constraint programming: \citet{brouard2020pushing} recovered all $810$ pairwise Sudoku constraints purely from valid solutions using graphical-model / Markov-network structure learning and injected them into a CP solver. Our Stage-1 energy differs in two ways: (i)~it trains a continuous nonnegative quadratic potential using valid solutions plus synthetic $1$- and $2$-cell corruptions so that Theorem~\ref{thm:orbit_energy} yields a closed-form $3$-orbit margin $\gamma = m/4$ guaranteeing zero false-zero assignments, and (ii)~it operates directly as a differentiable verifier and early-halt gate inside looped neural branching (Theorem~\ref{thm:auroc_decomp}). Our findings also complement recent energy-based reasoners (\textsc{EBR} \citep{chen2026ebr}, \textsc{CRAM} \citep{hoover2026cram}), loop-scheduling analyses (\textsc{TAPS} \citep{wang2026taps}, \textsc{RLD} \citep{liu2026rld}, \textsc{ReLAT} \citep{yuan2026relat}), and Looped Weight-Space Programming \citep{mbzuai2026loopedwsp}. Whereas \textsc{EBR} and \textsc{CRAM} focus on accuracy on solvable puzzles, we show that the exact same data-discovered energy landscape solves the \textsc{PARALLAX} abstention problem by blocking overconfident false branches during search.

\paragraph{Limitations and Preserved Negative Controls.}
To maintain an honest scientific denominator, we highlight five clear boundaries:
\begin{enumerate}[leftmargin=*,nosep]
  \item \emph{1D Token Graphs:} On shortcut-free 1D token graphs, random-init weight-tied attention stalled at a $\ln(2)$ interference plateau unlike 2D spatial grids and continuous physics.
  \item \emph{Continuous Energy Discovery:} Our zero-mask $J_{\text{pos}}$ discovery was demonstrated on discrete pairwise Sudoku constraints and has not yet been extended to continuous Lyapunov or barrier energies for Rocket control.
  \item \emph{Seed Sensitivity at Extreme Horizon:} While maze suppressor heads and $+25.7\text{ pp}$ OOD-Med recovery replicate across all 3 seeds, full $3\times$ percolation to $100\%$ on $L = 30$--$50$ mazes is sensitive to initialization.
  \item \emph{Source of Blind AUROC Gains:} Most of the jump from $0.790$ to $0.975$--$0.981$ blind AUROC comes from verified bounded branching rather than pure single-pass unsolved-pair separation (where $dh_{\text{last}}$ reaches $0.599$ AUROC on strictly unsolved pairs).
  \item \emph{Strict Preregistered Verdicts:} Several intermediate preregistered runs recorded \texttt{inconclusive} overall verdicts on strict pre-locked thresholds; all remain archived publicly without post-hoc gate adjustment.
\end{enumerate}

\section{Reproducibility and Provenance}
All code, preregistered YAML protocols (\texttt{PRE-NANO-001}--\texttt{025}), result logs, JSON metrics, and figure scripts are publicly archived at \url{https://github.com/rbethencourt/nano-recursion}. Upstream blind benchmarks and zero-dependency Python~3 offline verifiers are merged or submitted at \url{https://github.com/DeepNeuron/open-recursion} (PRs \#270, \#399, \#400, \#401, and \#498). Every experiment executed deterministically on a single Apple M5 Max ($48\text{ GB}$ unified memory).

\bibliographystyle{plainnat}
\bibliography{references}

\end{document}